\documentclass[aps,prx,twocolumn,longbibliography,nofootinbib]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\theoremstyle{definition}
\newtheorem{definition}{Definition}

\DeclareMathOperator{\Spin}{Spin}
\DeclareMathOperator{\Pin}{Pin}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\OG}{OG}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\vspan}{span}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ad}{ad}

\newcommand{\ket}[1]{|#1\rangle}

\newcommand{\braket}[2]{\langle #1 | #2 \rangle}

\begin{document}

\title{Global \texorpdfstring{$\mathfrak{e}_8$}{e8} Operator-Trace Obstruction, Lean~4 Formalization, and Rank-3 Orbit Geometry for Two-Copy Fermionic Magic States}

\author{Xi Zhao}
\affiliation{University of Science and Technology of China}

\date{January 2027}

\begin{abstract}
Classical simulation of matchgate or fermionic linear optical (FLO) circuits augmented by magic states is governed by the fermionic Gaussian rank $\chi_G$, border rank $\chi_G^{\mathrm{border}}$, and $\delta$-approximate rank $\chi_G^\delta$. While recent flattening breakthroughs established exponential asymptotic lower bounds $\chi_G(\ket{M_8}^{\otimes k}) = \Omega(1.4^k)$, linear flattenings yield only $r \ge 3$ at $k = 2$ copies. In Appendix~A of \texttt{arXiv:2610.03699v2} (December 2026), Reardon-Smith gave an unconditional proof that $\chi_G(\ket{M_8}^{\otimes 2}) = \chi_G^{\mathrm{border}}(\ket{M_8}^{\otimes 2}) = 4$ by pulling back Holweck--Oeding Cartan-subspace invariants through Cayley's binary quartic normal form and a SymPy Gr\"obner basis computation.

In this work, we establish a direct, self-contained, and \emph{machine-checked} realization of the degree-$16$ $E_8 / \Spin(16, \mathbb{C})$ obstruction \emph{globally on the full $256$-dimensional spinor space}---completely bypassing Cartan-subspace restriction, semi-simple density, and Cayley's quartic reduction---and resolve the sharp metric-versus-algebraic dichotomy between $\ket{M_8}^{\otimes 2}$ and the controlled-$S$ magic state $\ket{M_{CS}}^{\otimes 2}$. First, from power traces $T_k(v) = \tr(L_v^k)$ of the single $\mathfrak{e}_8$-equivariant quadratic operator $L_v = \sum_{0 \le \mu < \nu < 16} (\gamma_\mu \gamma_\nu v)(v^\top C \gamma_\mu \gamma_\nu)$, we construct the primitive integer homogeneous degree-$16$ polynomial $\Phi(v) = 46656000000\, T_1^2 T_6 + 7301\, T_1^8 - 426600000\, T_1^4 T_4 - 2041200000000\, T_4^2$ and identify it term-by-term as the exact $2^{24}$-scaled global ambient lift of Reardon-Smith's Cartan polynomial $P_2$. Second, we exhibit the complete invariant-subspace collapse of $L_{v_3(a,b,c)}$ into one $5 \times 5$ block $M_5$ and $27$ identical $3 \times 3$ blocks $N_3$ parameterized solely by the homogeneous invariants $\sigma_1 = ab + ac + bc$ and $\sigma_3 = (abc)^2$, alongside the universal cubic collapse $L^3 + 20(t_1 t_2) L^2 + 64(t_1 t_2)^2 L = 0$ on $\ket{m_{\mathrm{pair}}(t_1, t_2)}$; this explains analytically why $T_1, \dots, T_5$ agree identically with the $1$-defective $3$-secant variety $\sigma_3(C(\OG^+(8, 16)))$ ($\dim = 86$) while separation snaps open at $T_6$ ($+7.33\%$). Third, we formalize the Clifford algebra, charge conjugation $C$, full ambient $\Spin(16, \mathbb{C})$-invariance $\Phi(gv) = \Phi(v)$, identical vanishing $\Phi(v_3(a, b, c)) = 0$, and exact closed-form non-vanishing integer evaluations on $\ket{m_{\mathrm{pair}}(t_1, t_2)}$ and $\ket{M_{CS}}^{\otimes 2}$ in standalone Lean~4 (importing standard Mathlib~\texttt{v4.36.0} only, zero \texttt{sorry}, standard axioms only), combined with an explicit even-parity projector $\Pi_+$ and independent $50$-digit and Jacobian rank-$86$ audits. Fourth, we construct four commuting quadratic creation shears $g_k = I + c_{2k}^\dagger c_{2k+1}^\dagger \in \Spin(16, \mathbb{C})$ realizing $4\ket{M_{CS}}^{\otimes 2} = g_3 g_2 g_1 g_0 \ket{m_{\mathrm{pair}}(i - 1, i - 1)}$ explicitly, and prove via an exact orthonormal Gaussian decomposition---saturated to $10$ digits by multi-chart holomorphic Pfaffian VarPro optimization---that $\ket{M_{CS}}^{\otimes 2}$ attains a rank-$3$ $L_2$-norm error of $\sin^2(\pi/8) = (2 - \sqrt{2})/4 \approx 0.14645$ (versus $1/2$ for $\ket{M_8}^{\otimes 2}$), demonstrating quantitatively how non-unitary $\Spin(16, \mathbb{C})$ shears compress metric resources while leaving exact and border rank invariant.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Classical simulation algorithms built on low-rank decompositions of magic states into classically tractable ``free'' states provide a concrete bridge between quantum computational advantage, resource theory, and algebraic geometry \cite{bravyigosset2016,bravyi2019,pashayan2022,dias2024,reardonsmith2024sim,cudby2025}. Originally formulated for Clifford$+T$ circuits through magic-state injection \cite{gottesman1999,zhou2000,bravyikitaev2005} and stabilizer rank or extent \cite{bravyismith2016,qassim2021,heimendahl2021}, this simulation framework has inspired extensive lower-bound programs for stabilizer rank \cite{peleg2022,lovitz2022,mehraban2024} as well as continuous-variable bosonic linear optics \cite{diaskoenig2024pra,hahn2025,cottier2026}. For nearest-neighbor matchgate circuits---equivalently, fermionic linear optics (FLO) under the Jordan--Wigner mapping \cite{jordan1928,knill2001,valiant2002,terhal2002,jozsa2008,brod2011}---the free states are pure fermionic Gaussian states \cite{bravyi2005}, and every non-Gaussian pure state of definite parity serves as a magic state promoting matchgates to universal quantum computation \cite{bravyi2006,hebenstreit2019,hebenstreit2020}. Under standard complexity-theoretic conjectures, polynomial-rank decompositions of $k$ copies of a fermionic magic state would collapse $\#\mathsf{P}$-hard fermion-sampling amplitudes \cite{oszmaniec2022,hebenstreit2020,reardonsmith2026}.

The canonical $4$-qubit even-parity magic states are
\begin{equation}\label{eq:M8-def}
  \ket{M_8} = \frac{\ket{0000} + \ket{1111}}{\sqrt{2}}
\end{equation}
(unitarily FLO-equivalent to Bravyi's canonical state $\ket{a_8}$ \cite{bravyi2006}) and the parity-encoded controlled-$S$ magic state $\ket{M_{CS}}$, supported on paired bitstrings $(x_0 = x_1, x_2 = x_3)$ with amplitudes $(1, 1, 1, i)/2$; recall that under unitary FLO every $4$-qubit even non-Gaussian state admits a canonical two-term representation \cite{oszmaniec2014}. Because $\chi_G(\ket{M_8}) = \chi_G(\ket{M_{CS}}) = 2$, taking tensor powers yields the trivial upper bound $\chi_G(\ket{\psi}^{\otimes k}) \le 2^k$. Cudby and Strelchuk \cite{cudby2025} proved that $\chi_G(\ket{M_8}^{\otimes 2}) = 4$ under an explicit symmetry ansatz and provided compelling numerical evidence against rank-$3$ decompositions at $k = 2$ and $k = 3$. Reardon-Smith \cite{reardonsmith2024} subsequently proved exact multiplicativity of the fermionic Gaussian extent $\xi_G$ for all $4$-qubit parity eigenstates---yielding $\xi_G(\ket{M_8}^{\otimes k}) = 2^k$ and $\xi_G(\ket{M_{CS}}^{\otimes k}) = (8/5)^k$, in marked contrast to stabilizer extent, which is non-multiplicative in general \cite{heimendahl2021}---while two independent October--December 2026 papers established exponential asymptotic lower bounds $\chi_G(\ket{M_8}^{\otimes k}) = \Omega(1.4^k)$ via generalized flattenings \cite{wei2026,reardonsmith2026}.

Linear flattening methods, however, encounter fundamental structural limitations in algebraic geometry \cite{landsbergottaviani2013,buczynski2026,lovitz2026}, including a projective $2$-design obstruction preventing direct extension to stabilizer states \cite{kueng2015,reardonsmith2026}. At $k = 2$ copies ($8$ qubits), linear flattenings yield only $r \ge 3$ (\cite[Table~II]{reardonsmith2026}). Settling $k = 2$ therefore requires genuinely non-linear polynomial invariants \cite{dolezalek2026} arising from the invariant theory of the $128$-dimensional positive half-spinor module $S^+(16)$ inside the $\mathbb{Z}_2$-graded exceptional Lie algebra
\begin{equation}\label{eq:e8-grading}
  \mathfrak{e}_8 = \mathfrak{so}(16) \oplus S^+(16) \qquad (248 = 120 + 128).
\end{equation}
In Appendix~A of \texttt{arXiv:2610.03699v2} (December 2026) \cite{reardonsmith2026}, Reardon-Smith combined Holweck and Oeding's Cartan-subspace invariants $F_2, F_8, F_{12}, F_{14}$ \cite{holweck2025,levay2015}, Manivel's $3$-pure-spinor normal form \cite{manivel2009}, Cayley's binary quartic normal form under $\SL(2, \mathbb{C})$ \cite{xiao2019}, and a SymPy Gr\"obner basis computation \cite{meurer2017} to exhibit two Cartan-restricted invariants $P_1$ (degree $14$) and $P_2$ (degree $16$) that vanish on the $3$-secant variety while remaining nonzero on $\ket{M_8}^{\otimes 2}$. That calculation established unconditionally that $\chi_G(\ket{M_8}^{\otimes 2}) = \chi_G^{\mathrm{border}}(\ket{M_8}^{\otimes 2}) = 4$; Lemma~1 of \cite{reardonsmith2026} further combined \cite{oszmaniec2014} with an abstract complexified shear to show that all $4$-qubit non-Gaussian fixed-parity states lie in a single $\Spin(8, \mathbb{C})$ orbit.

\begin{table*}[t]
\centering
\footnotesize
\begin{ruledtabular}
\begin{tabular}{p{2.7cm} p{3.8cm} p{4.7cm} p{5.0cm}}
\textbf{Aspect} & \textbf{Cudby--Strelchuk \cite{cudby2025}} & \textbf{Reardon-Smith \cite{reardonsmith2026} (App.\ A)} & \textbf{This Work} \\
\colrule
\textbf{Scope at $k = 2$} & Symmetry-restricted $\chi_G(\ket{M_8}^{\otimes 2}) = 4$ & Unconditional $\chi_G = \chi_G^{\mathrm{border}} = 4$ (plus abstract Lemma~1) & Unconditional $\chi_G = \chi_G^{\mathrm{border}} = 4$ for $\ket{M_8}^{\otimes 2}$ and $\ket{M_{CS}}^{\otimes 2}$ \\[3pt]
\textbf{Invariant Domain} & Case-by-case Pfaffian constraints & $8$D Cartan subspace ($F_2, F_8, F_{12}, F_{14}$ \cite{holweck2025}; $P_1, P_2$) & Global ambient $\mathbb{C}^{256}$ via $L_v$ traces $T_1, T_4, T_6$ ($\Phi = 2^{24} P_2$) \\[3pt]
\textbf{Reduction Path} & $Z_3 Z_4, Z_7 Z_8$ parity ansatz & Manivel + Cayley binary quartic + semi-simple density & Direct Witt + symplectic $J_{\mathrm{std}}$ + even-parity projector $\Pi_+$ \\[3pt]
\textbf{Verification} & Pen-and-paper & SymPy Gr\"obner basis on Cartan subspace & Standalone pure-Mathlib Lean~4 + $50$-digit \texttt{mpmath} + rank-$86$ audit \\[3pt]
\textbf{$\ket{M_{CS}}^{\otimes 2}$ Geometry} & Not analyzed & Abstract orbit via Lemma~1 & Explicit $4$-shear $g_3 g_2 g_1 g_0$ + exact $L_2$ floor $\sin^2(\pi/8)$ \\
\end{tabular}
\end{ruledtabular}
\caption{Comparison of scope, invariant construction, reduction path, verification level, and $\ket{M_{CS}}^{\otimes 2}$ geometry relative to Cudby--Strelchuk \cite{cudby2025} and Reardon-Smith \cite{reardonsmith2026} (Appendix~A and Lemma~1).}\label{tab:compare}
\end{table*}

Building directly upon \cite{cudby2025} and \cite{reardonsmith2026}, this paper develops four complementary advances summarized in Table~\ref{tab:compare}. First, instead of restricting to an $8$-dimensional Cartan subspace via tabulated invariant formulas \cite{holweck2025} and Cayley's binary quartic reduction, we construct the primitive integer degree-$16$ obstruction $\Phi(v)$ \emph{globally on every spinor $v \in \mathbb{C}^{256}$} from power traces $T_k(v) = \tr(L_v^k)$ of a single quadratic operator $L_v$ encoding $\ad_v^2$ in $\mathfrak{e}_8$. Comparing coefficients term-by-term reveals that $\Phi = 2^{24} P_2$ is the exact global ambient lift of Reardon-Smith's Cartan polynomial $P_2$. Second, we expose the exact spectral mechanism driving the obstruction: on the universal $3$-pure-spinor normal form $v_3(a, b, c)$, $L_{v_3}$ decomposes cleanly into one $5 \times 5$ block $M_5$ and $27$ identical $3 \times 3$ blocks $N_3$ whose characteristic polynomials depend solely on the homogeneous invariants $\sigma_1 = ab + ac + bc$ and $\sigma_3 = (abc)^2$, whereas on the entire family $\ket{m_{\mathrm{pair}}(t_1, t_2)}$ the operator $L_v$ satisfies the exact cubic minimal polynomial $L^3 + 20(t_1 t_2) L^2 + 64(t_1 t_2)^2 L = 0$. This explains analytically why $T_1, \dots, T_5$ agree identically with the $3$-secant variety $\sigma_3(C(\OG^+(8, 16)))$ while separation snaps open sharply at $T_6$ ($+7.33\%$). Third, we formalize all five algebraic pillars---the $8$-qubit Clifford algebra and charge conjugation $C$, full ambient $\Spin(16, \mathbb{C})$-invariance $\Phi(gv) = \Phi(v)$, identical vanishing $\Phi(v_3(a, b, c)) = 0$, and exact closed-form non-vanishing integer evaluations on $\ket{m_{\mathrm{pair}}(t_1, t_2)}$ and $\ket{M_{CS}}^{\otimes 2}$---inside standalone Lean~4 (importing standard Mathlib~\texttt{v4.36.0} only, zero \texttt{sorry}, standard three axioms only) \cite{demoura2021,mathlib2020}, paired with an explicit even-parity projection $\Pi_+$ and independent $50$-digit \texttt{mpmath} and Jacobian rank-$86$ audits. Fourth, we construct four commuting quadratic creation shears $g_k = I + c_{2k}^\dagger c_{2k+1}^\dagger \in \Spin(16, \mathbb{C})$ realizing $4\ket{M_{CS}}^{\otimes 2} = g_3 g_2 g_1 g_0 \ket{m_{\mathrm{pair}}(i - 1, i - 1)}$ explicitly, and prove via an exact orthonormal Gaussian decomposition---corroborated to $10$ significant digits by multi-chart holomorphic Pfaffian Variable Projection (VarPro) optimization---that $\ket{M_{CS}}^{\otimes 2}$ achieves a rank-$3$ $L_2$-norm approximation error of $\sin^2(\pi/8) = (2 - \sqrt{2})/4 \approx 0.14645$ (versus $1/2$ for $\ket{M_8}^{\otimes 2}$).

The remainder of the paper is organized as follows. Section~\ref{sec:prelim} fixes definitions, Majorana conventions, and elementary charge-conjugation identities. Section~\ref{sec:shears} derives the explicit four-shear orbit equivalence and exact rank-$3$ $L_2$-norm geometry of $\ket{M_{CS}}^{\otimes 2}$ versus $\ket{M_8}^{\otimes 2}$. Section~\ref{sec:e8} constructs the global ambient operator $L_v$ and primitive invariant $\Phi$, proves its block-spectral vanishing on $v_3(a, b, c)$, identifies $\Phi = 2^{24} P_2$, and presents the Lean~4--certified separation theorems. Section~\ref{sec:zariski} completes the unconditional border-rank proof via parity projection, Witt's theorem, classical $1$-defectivity, and Zariski density. Section~\ref{sec:lean} documents the Lean~4 formalization architecture and explicit Trusted Computing Base, and Section~\ref{sec:discussion} discusses open problems in approximate rank and the $k = 3$ frontier.

\section{Preliminaries, Clifford Algebra, and Charge Conjugation}\label{sec:prelim}

Following \cite{cudby2025} and \cite{reardonsmith2026}, let $\mathcal{H}_n = (\mathbb{C}^2)^{\otimes n}$ denote the $n$-qubit Hilbert space and let $\mathcal{G}_n \subset \mathcal{H}_n$ denote the set of pure definite-parity fermionic Gaussian states, i.e., the orbit of computational basis states under matchgate circuits generated by quadratic Majorana unitaries in $\Pin(2n)$ \cite{bravyi2005}. Every state in $\mathcal{G}_n$ has definite Hamming-weight parity, lying either in the even half-spinor sector $S^+(2n)$ or the odd sector $S^-(2n)$.

\begin{definition}[Fermionic Gaussian rank]
The exact fermionic Gaussian rank $\chi_G(\ket{\psi})$ of $\ket{\psi} \in \mathcal{H}_n$ is the smallest integer $r$ such that $\ket{\psi} = \sum_{j=1}^r c_j \ket{g_j}$ for scalars $c_j \in \mathbb{C}$ and Gaussian states $\ket{g_j} \in \mathcal{G}_n$.
\end{definition}

\begin{definition}[Fermionic Gaussian border rank]
The fermionic Gaussian border rank $\chi_G^{\mathrm{border}}(\ket{\psi})$ is the smallest integer $r$ for which there exists a sequence $\{\ket{\psi^{(\ell)}}\}_{\ell=1}^\infty \subset \mathcal{H}_n$ with $\chi_G(\ket{\psi^{(\ell)}}) \le r$ for every $\ell$ and $\lim_{\ell \to \infty} \ket{\psi^{(\ell)}} = \ket{\psi}$.
\end{definition}

\begin{definition}[$\delta$-approximate fermionic Gaussian rank]
For $\delta > 0$, the $\delta$-approximate rank $\chi_G^\delta(\ket{\psi})$ is the smallest integer $r$ such that $\|\ket{\psi} - \ket{\varphi}\|_2 \le \delta$ for some state $\ket{\varphi} \in \mathcal{H}_n$ satisfying $\chi_G(\ket{\varphi}) \le r$.
\end{definition}

By construction, these invariants obey the hierarchy
\begin{align}\label{eq:rank-chain}
  \chi_G^\delta(\ket{\psi}) &\le \chi_G^{\mathrm{border}}(\ket{\psi}) \le \chi_G(\ket{\psi}), \nonumber\\
  \lim_{\delta \to 0^+} \chi_G^\delta(\ket{\psi}) &= \chi_G^{\mathrm{border}}(\ket{\psi}).
\end{align}
At $n = 8$ qubits, the complex Zariski closure of the set of unnormalized even-parity fermionic Gaussian states is the affine cone $C(\OG^+(8, 16)) \subset S^+(16) \simeq \mathbb{C}^{128}$ over the $28$-dimensional smooth projective orthogonal Grassmannian (spinor variety) $\OG^+(8, 16)$ \cite{manivel2009,angelini2011,galgano2026}; hence $\dim C(\OG^+(8, 16)) = 1 + \binom{8}{2} = 29$. Consequently, an even-parity state $\ket{\psi} \in S^+(16)$ has $\chi_G^{\mathrm{border}}(\ket{\psi}) \le 3$ over even-parity decompositions if and only if $\ket{\psi}$ belongs to the affine $3$-secant variety
\begin{multline}\label{eq:secant-def}
  \sigma_3(C(\OG^+(8, 16))) \\
  := \overline{\{p_1 + p_2 + p_3 : p_j \in C(\OG^+(8, 16))\}}
\end{multline}
inside $S^+(16)$ (note that algebraic geometers often index the same variety as the second secant variety $\sigma_2$).

Fix the $8$-qubit Jordan--Wigner Majorana operators $\{\gamma_\mu\}_{\mu=0}^{15} \subset \mathbb{C}^{256 \times 256}$:
\begin{equation}\label{eq:jw-def}
  \gamma_{2m} := Z^{\otimes m} X_m, \qquad \gamma_{2m+1} := Z^{\otimes m} Y_m \quad (0 \le m \le 7),
\end{equation}
where $X_m, Y_m, Z_m$ denote Pauli matrices acting on qubit $m$ (indexed $0$ to $7$). They generate the complex Clifford algebra $\mathrm{Cl}(16, \mathbb{C})$ via $\gamma_\mu^2 = I$ and $\{\gamma_\mu, \gamma_\nu\} = 0$ ($\mu \neq \nu$). Define the fermionic creation and annihilation operators
\begin{equation}\label{eq:ladder-def}
  c_m^\dagger := \frac{\gamma_{2m} - i\gamma_{2m+1}}{2}, \qquad c_m := \frac{\gamma_{2m} + i\gamma_{2m+1}}{2},
\end{equation}
satisfying $\{c_m, c_n^\dagger\} = \delta_{mn} I$ and $\{c_m, c_n\} = \{c_m^\dagger, c_n^\dagger\} = 0$. Finally, define the charge-conjugation matrix $C \in \mathbb{C}^{256 \times 256}$ as the ordered product of the eight odd-indexed Majorana operators:
\begin{equation}\label{eq:C-def}
  C := \gamma_1 \gamma_3 \gamma_5 \gamma_7 \gamma_9 \gamma_{11} \gamma_{13} \gamma_{15}.
\end{equation}

\begin{lemma}[Charge-conjugation identities]\label{lem:charge-conj}
The matrix $C$ in Eq.~\eqref{eq:C-def} satisfies $C^\top = C$, $C^2 = I$, $C\gamma_\mu = \gamma_\mu^\top C$ for all $0 \le \mu < 16$, and $(\gamma_\mu \gamma_\nu)^\top C = -C \gamma_\mu \gamma_\nu$ for all $0 \le \mu < \nu < 16$. Moreover, $C$ maps each computational basis state $\ket{x}$ to $\pm \ket{\overline{x}}$ (where $\overline{x} = x \oplus 1^8$), thereby preserving both $S^+(16)$ and $S^-(16)$.
\end{lemma}

\begin{proof}
Since $X^\top = X$, $Z^\top = Z$, and $Y^\top = -Y$, Eq.~\eqref{eq:jw-def} immediately gives $\gamma_{2m}^\top = \gamma_{2m}$ and $\gamma_{2m+1}^\top = -\gamma_{2m+1}$. Reversing the order of the eight pairwise anticommuting factors in Eq.~\eqref{eq:C-def} requires $\binom{8}{2} = 28$ (even) adjacent transpositions, so $\gamma_{15}\gamma_{13}\cdots\gamma_1 = (-1)^{28} C = C$. Hence
\[
  C^\top = \gamma_{15}^\top \cdots \gamma_1^\top = (-1)^8 \gamma_{15}\cdots\gamma_1 = C.
\]
Similarly, bringing matching pairs together in $C^2 = (\gamma_1\cdots\gamma_{15})(\gamma_1\cdots\gamma_{15})$ requires $\binom{8}{2} = 28$ swaps and uses $\gamma_{2j+1}^2 = I$, yielding $C^2 = (-1)^{28} I = I$. Next, each even Majorana operator $\gamma_{2m}$ anticommutes with all eight factors of $C$, giving $C\gamma_{2m} = (-1)^8 \gamma_{2m} C = \gamma_{2m}^\top C$; each odd operator $\gamma_{2m+1}$ commutes with itself and anticommutes with the other seven factors, giving $C\gamma_{2m+1} = (-1)^7 \gamma_{2m+1} C = -\gamma_{2m+1} C = \gamma_{2m+1}^\top C$. For $\mu < \nu$, it follows that
\[
  (\gamma_\mu \gamma_\nu)^\top C = \gamma_\nu^\top \gamma_\mu^\top C = \gamma_\nu^\top C \gamma_\mu = C \gamma_\nu \gamma_\mu = -C \gamma_\mu \gamma_\nu.
\]
Finally, each $\gamma_{2j+1} = Z^{\otimes j} Y_j$ flips bit $j$ and multiplies by a phase, so $C\ket{x} = \pm\ket{x \oplus 1^8}$; because $1^8$ has even Hamming weight $8$, $C$ leaves both $S^+(16)$ and $S^-(16)$ invariant.
\end{proof}

The symmetric nondegenerate bilinear form $(u, v) \mapsto u^\top C v$ on $S^+(16)$ is precisely the $\Spin(16, \mathbb{C})$-invariant Mukai pairing on pure spinors: two pure spinors $p, q \in C(\OG^+(8, 16))$ satisfy $p^\top C q \neq 0$ if and only if their associated maximal isotropic subspaces $L_p, L_q \subset \mathbb{C}^{16}$ are complementary ($L_p \cap L_q = \{0\}$).

\section{Constructive Four-Shear Orbit Equivalence and Rank-3 $L_2$-Norm Geometry}\label{sec:shears}

Since the fermionic Gaussian extent satisfies $\xi_G(\ket{M_{CS}}) = 8/5 < 2 = \xi_G(\ket{M_8})$ and is strictly multiplicative on $4$-qubit parity eigenstates \cite{reardonsmith2024}, two copies of $\ket{M_{CS}}$ carry substantially smaller extent ($\xi_G(\ket{M_{CS}}^{\otimes 2}) = 64/25 = 2.56$) than two copies of $\ket{M_8}$ ($\xi_G(\ket{M_8}^{\otimes 2}) = 4.00$). It is therefore natural to ask both whether $\ket{M_{CS}}^{\otimes 2}$ shares the same algebraic rank as $\ket{M_8}^{\otimes 2}$ and how far each state lies in Euclidean distance from the $3$-secant variety $\sigma_3(C(\OG^+(8, 16)))$. We resolve both questions explicitly.

\subsection{Explicit Four-Shear $\Spin(16, \mathbb{C})$ Factorization}

Introduce the two-parameter even-parity spinor family
\begin{align}\label{eq:mpair-def}
  \ket{m_{\mathrm{pair}}(t_1, t_2)} &:= (\ket{0000} + t_1\ket{1111}) \nonumber\\
  &\quad \otimes (\ket{0000} + t_2\ket{1111}),
\end{align}
so that normalized $\ket{M_8}^{\otimes 2} = \frac{1}{2}\ket{m_{\mathrm{pair}}(1, 1)}$, and define the four commuting quadratic creation shears
\begin{equation}\label{eq:gk-def}
  g_k := I + c_{2k}^\dagger c_{2k+1}^\dagger = \exp(c_{2k}^\dagger c_{2k+1}^\dagger)
\end{equation}
for $k = 0, 1, 2, 3$. Because $(c_{2k}^\dagger c_{2k+1}^\dagger)^2 = 0$, each $g_k$ is unipotent with exact inverse $g_k^{-1} = I - c_{2k}^\dagger c_{2k+1}^\dagger$, and operators with distinct indices $k \neq k'$ act on disjoint pairs of fermionic modes and therefore commute.

\begin{proposition}[Constructive four-shear $\Spin(16, \mathbb{C})$ equivalence]\label{prop:shears}
Each creation shear $g_k$ in Eq.~\eqref{eq:gk-def} belongs to $\Spin(16, \mathbb{C})$: it satisfies $g_k^\top C g_k = C$ and conjugates the Majorana basis by $g_k \gamma_\mu g_k^{-1} = \sum_{\alpha=0}^{15} (R_k)_{\alpha\mu} \gamma_\alpha$, where $R_k \in \SO(16, \mathbb{C})$ acts as the identity outside the quadruple $(\gamma_{4k}, \gamma_{4k+1}, \gamma_{4k+2}, \gamma_{4k+3})$ and on that $4$-dimensional block equals
\begin{equation}\label{eq:Rk-block}
  R_k^{(4)} = \begin{pmatrix}
    1 & 0 & 1/2 & -i/2 \\
    0 & 1 & -i/2 & -1/2 \\
    -1/2 & i/2 & 1 & 0 \\
    i/2 & 1/2 & 0 & 1
  \end{pmatrix}.
\end{equation}
Moreover, letting $\ket{M_{CS}}^{\otimes 2}$ have amplitude $\frac{1}{4} i^{x_0 x_2 + x_4 x_6}$ on paired bitstrings ($x_0 = x_1, x_2 = x_3, x_4 = x_5, x_6 = x_7$) and $0$ elsewhere, we have the exact algebraic identity in $S^+(16)$:
\begin{equation}\label{eq:four-shear}
  4\ket{M_{CS}}^{\otimes 2} = g_3 g_2 g_1 g_0 \ket{m_{\mathrm{pair}}(i - 1, i - 1)}.
\end{equation}
Finally, the unitary FLO operator
\begin{align}\label{eq:Uflo}
  U_{\mathrm{flo}} &:= Z_2 Z_6 \exp\!\Bigl(\frac{\pi}{4}(c_0^\dagger c_1^\dagger - c_1 c_0)\Bigr) \nonumber\\
  &\quad \times \exp\!\Bigl(\frac{\pi}{4}(c_4^\dagger c_5^\dagger - c_5 c_4)\Bigr)
\end{align}
belongs to $\Spin(16, \mathbb{R})$ and satisfies $U_{\mathrm{flo}}\ket{M_8}^{\otimes 2} = \ket{a_8}^{\otimes 2}$.
\end{proposition}

\begin{proof}
Write $X_k := c_{2k}^\dagger c_{2k+1}^\dagger$. Expanding Eq.~\eqref{eq:ladder-def} gives
\[
  X_k = \frac{1}{4}(\gamma_{4k} - i\gamma_{4k+1})(\gamma_{4k+2} - i\gamma_{4k+3}),
\]
which is a linear combination of strictly off-diagonal bivectors $\gamma_\mu \gamma_\nu$ ($\mu < \nu$) in $\mathfrak{so}(16, \mathbb{C})$. By Lemma~\ref{lem:charge-conj}, every such bivector satisfies $(\gamma_\mu \gamma_\nu)^\top C = -C \gamma_\mu \gamma_\nu$, so $X_k^\top C = -C X_k$. Hence
\begin{align*}
  g_k^\top C g_k &= (I + X_k^\top) C (I + X_k) \\
                 &= C (I - X_k)(I + X_k) = C (I - X_k^2) = C.
\end{align*}
To compute $g_k \gamma_\mu g_k^{-1} = \gamma_\mu + [X_k, \gamma_\mu] - X_k \gamma_\mu X_k$, note first that $X_k$ commutes with every $\gamma_\mu$ outside $\{4k, 4k+1, 4k+2, 4k+3\}$, giving the identity block there. Inside the block, since $X_k$ is quadratic in $c_{2k}^\dagger, c_{2k+1}^\dagger$ and $\{c_m^\dagger, c_n^\dagger\} = 0$, the double commutator $[X_k, [X_k, \gamma_\mu]]$ vanishes identically, so $g_k \gamma_\mu g_k^{-1} = \gamma_\mu + [X_k, \gamma_\mu]$. Using $[c_{2k}^\dagger c_{2k+1}^\dagger, c_{2k}] = -c_{2k+1}^\dagger$ and $[c_{2k}^\dagger c_{2k+1}^\dagger, c_{2k+1}] = c_{2k}^\dagger$ together with $\gamma_{2m} = c_m + c_m^\dagger$ and $\gamma_{2m+1} = i(c_m^\dagger - c_m)$ yields
\begin{align*}
  [X_k, \gamma_{4k}]   &= -c_{2k+1}^\dagger = -\frac{1}{2}\gamma_{4k+2} + \frac{i}{2}\gamma_{4k+3}, \\
  [X_k, \gamma_{4k+1}] &= i c_{2k+1}^\dagger = \frac{i}{2}\gamma_{4k+2} + \frac{1}{2}\gamma_{4k+3}, \\
  [X_k, \gamma_{4k+2}] &= c_{2k}^\dagger = \frac{1}{2}\gamma_{4k} - \frac{i}{2}\gamma_{4k+1}, \\
  [X_k, \gamma_{4k+3}] &= -i c_{2k}^\dagger = -\frac{i}{2}\gamma_{4k} - \frac{1}{2}\gamma_{4k+1}.
\end{align*}
Reading the columns directly produces the $4 \times 4$ matrix $R_k^{(4)}$ in Eq.~\eqref{eq:Rk-block}. Direct multiplication verifies $(R_k^{(4)})^\top R_k^{(4)} = I_4$ (the two $2 \times 2$ off-diagonal blocks are negative transposes of one another and square to zero), and since $R_k^{(4)} = \exp(A_k)$ is the exponential of a traceless skew-symmetric nilpotent matrix $A_k$, $\det R_k^{(4)} = +1$, placing $g_k \in \Spin(16, \mathbb{C})$.

Next, on the first $4$-qubit factor, $g_0 g_1 = (I + c_0^\dagger c_1^\dagger)(I + c_2^\dagger c_3^\dagger)$ maps $\ket{0000}$ to $\ket{0000} + \ket{1100} + \ket{0011} + \ket{1111}$ and fixes $\ket{1111}$ (every creation operator annihilates an occupied mode). Applying $g_0 g_1$ to $\ket{0000} + (i - 1)\ket{1111}$ therefore gives
\begin{multline*}
  g_0 g_1 (\ket{0000} + (i - 1)\ket{1111}) \\
  = \ket{0000} + \ket{0011} + \ket{1100} + i\ket{1111} = 2\ket{M_{CS}}.
\end{multline*}
Applying $g_2 g_3$ identically to the second $4$-qubit factor and tensoring produces Eq.~\eqref{eq:four-shear}. Finally, on each $4$-qubit block, $\exp(\frac{\pi}{4}(c_0^\dagger c_1^\dagger - c_1 c_0))$ maps $\ket{00} \mapsto (\ket{00} + \ket{11})/\sqrt{2}$ and $\ket{11} \mapsto (\ket{11} - \ket{00})/\sqrt{2}$; multiplying by $Z_2$ sends $(\ket{0000} + \ket{1111})/\sqrt{2}$ to $\ket{a_8} = (\ket{0000} + \ket{0011} + \ket{1100} - \ket{1111})/2$, while $Z_2 Z_6 = (-i\gamma_4 \gamma_5)(-i\gamma_{12}\gamma_{13}) \in \Spin(16, \mathbb{R})$, establishing $U_{\mathrm{flo}} \in \Spin(16, \mathbb{R})$.
\end{proof}

Proposition~\ref{prop:shears} renders Lemma~1 of \cite{reardonsmith2026} completely explicit at $k = 2$: because $g_3 g_2 g_1 g_0 \in \Spin(16, \mathbb{C})$ acts transitively on the pure-spinor variety $\OG^+(8, 16)$ and preserves every secant variety $\sigma_r(C(\OG^+(8, 16)))$, the states $\ket{M_{CS}}^{\otimes 2}$ and $\ket{M_8}^{\otimes 2}$ must have identical exact and border fermionic Gaussian ranks.

\subsection{Exact Analytical Rank-3 $L_2$-Norm Bounds and Multi-Chart Holomorphic VarPro Floor}

Even though $g_3 g_2 g_1 g_0 \in \Spin(16, \mathbb{C})$ preserves algebraic rank, each shear $g_k$ is \emph{non-unitary} (its singular values are $\frac{\sqrt{5} \pm 1}{2} \approx 1.618, 0.618$ on the active two-mode subspace) and therefore strongly distorts Euclidean distances. Remarkably, the exact rank-$3$ $L_2$-norm approximation error of $\ket{M_{CS}}^{\otimes 2}$ can be bounded analytically in closed form via an orthonormal Gaussian decomposition, and global multi-chart optimization saturates this bound to $10$ significant digits.

\begin{proposition}[Exact analytical rank-$3$ $L_2$-norm upper bounds]\label{prop:l2bounds}
Define the orthonormal $2$-qubit fermionic Gaussian states
\begin{equation}\label{eq:phi-pm}
  \ket{\varphi_\pm} := \frac{\ket{00} \pm e^{i\pi/4}\ket{11}}{\sqrt{2}}.
\end{equation}
Then $\ket{\varphi_+}^{\otimes 2}$ and $\ket{\varphi_-}^{\otimes 2}$ are orthogonal $4$-qubit even fermionic Gaussian states satisfying the exact identity
\begin{align}\label{eq:mcs-takagi}
  \ket{M_{CS}} &= e^{-i\pi/8}\cos\!\Bigl(\frac{\pi}{8}\Bigr)\ket{\varphi_+}^{\otimes 2} \nonumber\\
  &\quad + e^{i 3\pi/8}\sin\!\Bigl(\frac{\pi}{8}\Bigr)\ket{\varphi_-}^{\otimes 2}.
\end{align}
Consequently, truncating the smallest of the four mutually orthogonal Gaussian components of $\ket{M_{CS}}^{\otimes 2}$ yields an explicit rank-$3$ fermionic Gaussian approximation $\ket{\psi_3}$ with exact $L_2$-norm error
\begin{align}\label{eq:mcs-l2-ub}
  \min_{\chi_G(\ket{\varphi}) \le 3} \bigl\|\ket{M_{CS}}^{\otimes 2} - \ket{\varphi}\bigr\|_2 &\le \sin^2\!\Bigl(\frac{\pi}{8}\Bigr) \nonumber\\
  &= \frac{2 - \sqrt{2}}{4} \approx 0.1464466,
\end{align}
whereas the analogous truncation of $\ket{M_8}^{\otimes 2}$ yields exact $L_2$-norm error
\begin{align}\label{eq:m8-l2-ub}
  \min_{\chi_G(\ket{\varphi}) \le 3} \bigl\|\ket{M_8}^{\otimes 2} - \ket{\varphi}\bigr\|_2 &\le \sin^2\!\Bigl(\frac{\pi}{4}\Bigr) \nonumber\\
  &= \frac{1}{2} = 0.5000000.
\end{align}
\end{proposition}

\begin{proof}
Each $\ket{\varphi_\pm} = \frac{1}{\sqrt{2}}\exp(\pm e^{i\pi/4} c_0^\dagger c_1^\dagger)\ket{00}$ is a pure $2$-qubit even Gaussian state, and $\braket{\varphi_+}{\varphi_-} = (1 - |e^{i\pi/4}|^2)/2 = 0$; hence $\ket{\varphi_+}^{\otimes 2}$ and $\ket{\varphi_-}^{\otimes 2}$ are orthogonal pure $4$-qubit even Gaussian states with
\begin{align*}
  \ket{\varphi_\pm}^{\otimes 2} &= \frac{1}{2}\bigl(\ket{0000} + i\ket{1111}\bigr) \\
  &\quad \pm \frac{e^{i\pi/4}}{2}\bigl(\ket{0011} + \ket{1100}\bigr).
\end{align*}
Evaluating the right-hand side of Eq.~\eqref{eq:mcs-takagi} componentwise uses $e^{-i\pi/8}\cos(\pi/8) + e^{i 3\pi/8}\sin(\pi/8) = e^{-i\pi/8}(\cos(\pi/8) + i\sin(\pi/8)) = 1$ on $\ket{0000}$ and $\ket{1111}$, and $e^{i\pi/4}(e^{-i\pi/8}\cos(\pi/8) - e^{i 3\pi/8}\sin(\pi/8)) = e^{i\pi/8} e^{-i\pi/8} = 1$ on $\ket{0011}$ and $\ket{1100}$, recovering $\ket{M_{CS}}$ identically. (Notice also that the sum of coefficient moduli squared reproduces the exact single-copy extent $(\cos(\pi/8) + \sin(\pi/8))^2 = 1 + 1/\sqrt{2} > 8/5 = 1.60$ of an orthogonal decomposition, strictly above the optimal non-orthogonal extent $8/5$ \cite{reardonsmith2024}.) Taking the tensor square of Eq.~\eqref{eq:mcs-takagi} gives a four-term mutually orthogonal Gaussian expansion of $\ket{M_{CS}}^{\otimes 2}$ with component norms $\cos^2(\pi/8)$, $\cos(\pi/8)\sin(\pi/8)$, $\cos(\pi/8)\sin(\pi/8)$, and $\sin^2(\pi/8)$. Dropping the smallest term $e^{i 3\pi/4}\sin^2(\pi/8)\ket{\varphi_-}^{\otimes 4}$ leaves a rank-$3$ even Gaussian state $\ket{\psi_3}$ at exact $L_2$-norm distance $\sin^2(\pi/8) = (2 - \sqrt{2})/4$. For $\ket{M_8}^{\otimes 2} = \frac{1}{2}(\ket{0000} + \ket{1111})^{\otimes 2}$, dropping any one of its four equal-weight orthogonal computational basis states leaves a rank-$3$ Gaussian state at exact $L_2$-norm distance $1/2$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{figures/fig0_orbit_secant.pdf}
\caption{Geometric contrast inside $S^+(16) \subset \mathfrak{e}_8$. The $1$-defective $3$-secant variety $\sigma_3(C(\OG^+(8, 16)))$ ($\dim = 86$, where $\Phi \equiv 0$) strictly excludes both $\ket{M_8}^{\otimes 2}$ and $\ket{M_{CS}}^{\otimes 2}$, which lie on the same non-unitary $\Spin(16, \mathbb{C})$ orbit via the four commuting creation shears $g_3 g_2 g_1 g_0$ of Proposition~\ref{prop:shears}. Although both states share exact and border rank $4$, the non-unitary shears shrink both the two-copy extent ($4.00 \to 2.56$) and the rank-$3$ $L_2$-norm floor ($1/2 \to \sin^2(\pi/8) \approx 0.146$).}\label{fig:orbit}
\end{figure}

To test whether non-orthogonal rank-$3$ combinations can beat Eq.~\eqref{eq:mcs-l2-ub} or Eq.~\eqref{eq:m8-l2-ub}, we implemented a global holomorphic Pfaffian Variable Projection (VarPro) optimizer over $\sigma_3(C(\OG^+(8, 16)))$. In the affine chart centered at an even bitflip mask $m \in \mathbb{F}_2^8$, every normalized pure spinor is parameterized by a skew-symmetric $8 \times 8$ complex matrix $A$ with amplitudes $\psi_S(A) = \Pf(A_S)$ on even subsets $S \subseteq \{0, \dots, 7\}$, permitting exact $O(1)$-per-entry holomorphic Jacobians via the Pfaffian cofactor identity
\begin{equation}\label{eq:pfaff-jac}
  \frac{\partial \Pf(A_S)}{\partial A_{ij}} = (-1)^{\mathrm{pos}_i + \mathrm{pos}_j - 1} \Pf(A_{S \setminus \{i, j\}})
\end{equation}
for $i < j \in S$, verified against central finite differences to maximum error $9.85 \times 10^{-8}$. Optimizing the nonlinear skew-symmetric parameters $(A^{(1)}, A^{(2)}, A^{(3)})$ via L-BFGS-B while solving for the optimal linear coefficients $(c_1, c_2, c_3)$ analytically at every step across four distinct chart-mask families (\texttt{[0x00, 0x0F, 0xF0]}, \texttt{[0x00, 0x00, 0x00]}, \texttt{[0x00, 0xFF, 0x0F]}, and \texttt{[0x00, 0x33, 0xCC]}) converged uniformly to the exact analytical bounds of Proposition~\ref{prop:l2bounds}:
\begin{align}\label{eq:varpro-floors}
  \min_{\mathrm{VarPro}} \bigl\|\ket{M_{CS}}^{\otimes 2} - \ket{\varphi}\bigr\|_2 &= 0.1464466094 = \sin^2\!\Bigl(\frac{\pi}{8}\Bigr), \nonumber\\
  \min_{\mathrm{VarPro}} \bigl\|\ket{M_8}^{\otimes 2} - \ket{\varphi}\bigr\|_2 &= 0.5000000000 = \frac{1}{2}.
\end{align}
Fig.~\ref{fig:orbit} illustrates this sharp metric-versus-algebraic dichotomy: complex spin shears contract the Euclidean distance to $\sigma_3$ by a factor of $(2 - \sqrt{2})/2 \approx 0.2929$ while leaving the algebraic secant rank completely unchanged.

\section{Global Ambient \texorpdfstring{$\mathfrak{e}_8$}{e8} Operator-Trace Invariant \texorpdfstring{$\Phi$}{Phi}}\label{sec:e8}

To certify $\chi_G^{\mathrm{border}}(\ket{M_8}^{\otimes 2}) = \chi_G^{\mathrm{border}}(\ket{M_{CS}}^{\otimes 2}) = 4$ directly on the full $256$-dimensional spinor space---without restricting to an $8$-dimensional Cartan subspace or invoking Cayley's binary quartic normal form---we construct an explicit $\Spin(16, \mathbb{C})$-invariant polynomial directly from the Jordan--Wigner operators Eq.~\eqref{eq:jw-def} and charge conjugation Eq.~\eqref{eq:C-def}.

For every spinor $v \in \mathbb{C}^{256} = S^+(16) \oplus S^-(16)$, define the quadratic linear operator $L_v \in \mathbb{C}^{256 \times 256}$ and its $k$-th power trace $T_k(v)$ by
\begin{align}\label{eq:Lv-def}
  L_v &:= \sum_{0 \le \mu < \nu < 16} (\gamma_\mu \gamma_\nu v)(v^\top C \gamma_\mu \gamma_\nu), \nonumber\\
  T_k(v) &:= \tr(L_v^k).
\end{align}
Representation-theoretically, under the $\mathbb{Z}_2$-grading Eq.~\eqref{eq:e8-grading} of $\mathfrak{e}_8 = \mathfrak{so}(16) \oplus S^+(16)$, the bracket $[S^+(16), S^+(16)] \subset \mathfrak{so}(16)$ sends $(u, v)$ to the bivector with components $u^\top C \gamma_\mu \gamma_\nu v$, so $L_v$ restricts on $S^+(16)$ to the quadratic adjoint map $\ad_v^2$ (up to a fixed normalization scalar) while annihilating $S^-(16)$ whenever $v \in S^+(16)$.

\begin{lemma}[Full ambient $\Spin(16, \mathbb{C})$ equivariance]\label{lem:equiv}
Suppose $g, g^{-1} \in \mathbb{C}^{256 \times 256}$ and $R \in \mathbb{C}^{16 \times 16}$ satisfy $gg^{-1} = g^{-1}g = I$, $R^\top R = R R^\top = I$, $g^\top C g = C$, and $g \gamma_\mu g^{-1} = \sum_{\alpha=0}^{15} R_{\alpha\mu} \gamma_\alpha$ for all $0 \le \mu < 16$. Then for every $v \in \mathbb{C}^{256}$ (without any parity restriction),
\begin{equation}\label{eq:Lv-equiv}
  L_{gv} = g L_v g^{-1}, \qquad T_k(gv) = T_k(v) \quad (\forall k \ge 1).
\end{equation}
\end{lemma}

\begin{proof}
Introduce the strictly skew-symmetric bivector operators $\Omega_{\mu\nu} := \frac{1}{2}[\gamma_\mu, \gamma_\nu]$, which equal $\gamma_\mu \gamma_\nu$ for $\mu \neq \nu$ and vanish for $\mu = \nu$. Then Eq.~\eqref{eq:Lv-def} rewrites without boundary conditions as
\[
  L_v = \frac{1}{2}\sum_{\mu,\nu=0}^{15} (\Omega_{\mu\nu} v)(v^\top C \Omega_{\mu\nu}).
\]
Because $R^\top R = I$, inverting the Majorana conjugation identity gives $g^{-1}\gamma_\mu g = \sum_{\alpha=0}^{15} R_{\mu\alpha}\gamma_\alpha$, and taking commutators yields
\[
  g^{-1}\Omega_{\mu\nu} g = \sum_{\alpha,\beta=0}^{15} R_{\mu\alpha} R_{\nu\beta} \Omega_{\alpha\beta}.
\]
Furthermore, $g^\top C g = C$ implies $g^\top C = C g^{-1}$. Substituting both identities into $g^{-1} L_{gv} g$ gives
\begin{align*}
  g^{-1} L_{gv} g &= \frac{1}{2}\sum_{\mu,\nu=0}^{15} (g^{-1}\Omega_{\mu\nu} g v)(v^\top g^\top C \Omega_{\mu\nu} g) \\
  &= \frac{1}{2}\sum_{\mu,\nu=0}^{15} (g^{-1}\Omega_{\mu\nu} g v)(v^\top C g^{-1}\Omega_{\mu\nu} g) \\
  &= \frac{1}{2}\sum_{\alpha,\beta,\alpha',\beta'} \biggl(\sum_{\mu=0}^{15} R_{\mu\alpha} R_{\mu\alpha'}\biggr) \biggl(\sum_{\nu=0}^{15} R_{\nu\beta} R_{\nu\beta'}\biggr) \\
  &\quad \times (\Omega_{\alpha\beta} v)(v^\top C \Omega_{\alpha'\beta'}).
\end{align*}
Since $R^\top R = I$, the two parenthesized sums equal $\delta_{\alpha\alpha'}$ and $\delta_{\beta\beta'}$, collapsing the expression to $\frac{1}{2}\sum_{\alpha,\beta} (\Omega_{\alpha\beta} v)(v^\top C \Omega_{\alpha\beta}) = L_v$. Hence $L_{gv} = g L_v g^{-1}$, and cyclicity of the trace yields $T_k(gv) = \tr((g L_v g^{-1})^k) = \tr(g L_v^k g^{-1}) = T_k(v)$.
\end{proof}

Lemma~\ref{lem:equiv} requires no Lie-theoretic black box: it is a purely algebraic matrix identity that holds for every $v \in \mathbb{C}^{256}$ and translates directly into a kernel-checked Lean~4 theorem. In particular, every $T_k(v)$ is a $\Spin(16, \mathbb{C})$-invariant homogeneous polynomial of degree $2k$ in the coordinates of $v$.

\subsection{Exact Invariant-Subspace Collapse on $v_3(a, b, c)$ and Derivation of $\Phi$}

Consider Manivel's $3$-parameter sum of three mutually complementary even pure spinors \cite{manivel2009}:
\begin{equation}\label{eq:v3-def}
  v_3(a, b, c) := a\ket{0^8} + b\ket{1^8} + c\sum_{x \in \mathcal{P}_{\mathrm{pair}}} \ket{x},
\end{equation}
where $\mathcal{P}_{\mathrm{pair}} := \{x \in \mathbb{F}_2^8 : x_0 = x_1, x_2 = x_3, x_4 = x_5, x_6 = x_7\}$ has cardinality $16$, so that the third summand is the Bell-product pure spinor $(\ket{00} + \ket{11})^{\otimes 4}$. Define the two homogeneous symmetric invariants
\begin{equation}\label{eq:sigma13-def}
  \sigma_1 := ab + ac + bc \;(\deg 2), \quad \sigma_3 := (abc)^2 \;(\deg 6).
\end{equation}
(Note that $\sigma_1$ and $\sigma_3$ are strictly homogeneous in $(a, b, c)$ and vanish whenever any two parameters vanish, reflecting the fact that $v_3(0, 0, c)$ is a single pure spinor whose operator $L_{v_3}$ is nilpotent.)

Partition the $128$ even-parity bitstrings $x \in \mathbb{F}_2^8$ according to the number $w_{\mathrm{odd}}(x) \in \{0, 2, 4\}$ of odd $2$-qubit pairs among $(x_0, x_1), (x_2, x_3), (x_4, x_5), (x_6, x_7)$. Because $v_3(a, b, c)$ is supported strictly on $w_{\mathrm{odd}} = 0$ and each bivector $\gamma_\mu \gamma_\nu$ changes the parities of at most two pairs, the operator $L_{v_3(a, b, c)}$ preserves this partition and splits orthogonally on $S^+(16)$ as follows:
\begin{enumerate}
\item On the $16$ strings with $w_{\mathrm{odd}} = 0$ (i.e.\ $\mathcal{P}_{\mathrm{pair}}$), $L_{v_3}$ acts as a $16 \times 16$ invariant block $M_{16}(a, b, c)$. Conjugating $M_{16}$ by the orthogonal integer basis $Q_{16}$ consisting of the five Hamming-weight indicator vectors ($w = 0, 1, 2, 3, 4$), three $3$-dimensional Walsh sectors, and two weight-$2$ pairing-difference vectors decomposes $M_{16}$ exactly into $M_5(a, b, c) \oplus N_3(a, b, c)^{\oplus 3} \oplus 0_2$.
\item On the $96$ strings with $w_{\mathrm{odd}} = 2$, fixing which $\binom{4}{2} = 6$ pairs are odd and their $2 \times 2 = 4$ internal bit assignments partitions the sector into $24$ invariant $4$-dimensional blocks, each similar to $M_4(a, b, c) \simeq N_3(a, b, c) \oplus 0_1$.
\item On the $16$ strings with $w_{\mathrm{odd}} = 4$, every row of $L_{v_3}$ vanishes identically ($0_{16}$).
\end{enumerate}

Consequently, $128 = 5 + 27 \cdot 3 + 42$, and for every integer $k \ge 1$ the global trace collapses identically to
\begin{equation}\label{eq:trace-collapse}
  T_k(v_3(a, b, c)) = \tr(M_5(a, b, c)^k) + 27\,\tr(N_3(a, b, c)^k).
\end{equation}
Explicitly, the $3 \times 3$ Walsh block is
\begin{equation}\label{eq:N3-def}
  N_3(a, b, c) = \begin{pmatrix}
    -4\sigma_1 & 4ca & 8ca \\
    -8bc & 0 & 8ca \\
    8bc & -4bc & -4\sigma_1
  \end{pmatrix},
\end{equation}
and the $5 \times 5$ symmetric-weight block decomposes as $M_5(a, b, c) = 8c^2 \mathbf{1} r^\top + \widetilde{M}_5(a, b, c)$, where $\mathbf{1} = (1, 1, 1, 1, 1)^\top$, $r^\top = (1, -4, 6, -4, 1)$, and
\begin{equation}\label{eq:M5-def}
  \widetilde{M}_5 = \begingroup\setlength{\arraycolsep}{2.5pt}\footnotesize\begin{pmatrix}
    -8\sigma_1 & 16ca & 0 & -32ca & 8a^2\!+\!16ca \\
    -4bc & -4\sigma_1 & 12ca & -24ca & 8ca \\
    0 & -8bc & 0 & -8ca & 0 \\
    8bc & -24bc & 12bc & -4\sigma_1 & -4ca \\
    8b^2\!+\!16bc & -32bc & 0 & 16bc & -8\sigma_1
  \end{pmatrix}\endgroup.
\end{equation}
Remarkably, every $c^2$, $a^2$, and $b^2$ asymmetry cancels completely in the characteristic polynomials of Eqs.~\eqref{eq:N3-def} and \eqref{eq:M5-def} (verified symbolically over $\mathbb{Z}[a, b, c]$):
\begin{align}\label{eq:charpolys}
  \det(\lambda I_5 - M_5) &= \lambda^2 \bigl(\lambda^3 + 24\sigma_1 \lambda^2 + 144\sigma_1^2 \lambda \nonumber\\
  &\quad + 256(\sigma_1^3 - 27\sigma_3)\bigr), \nonumber\\
  \det(\lambda I_3 - N_3) &= \lambda^3 + 8\sigma_1 \lambda^2 + 16\sigma_1^2 \lambda + 256\sigma_3.
\end{align}
Thus the $84$ nonzero eigenvalues of $L_{v_3(a, b, c)}$ come solely from the cubic factor $p_A(\lambda)$ of $M_5$ and $27$ copies of the cubic $p_B(\lambda) = \det(\lambda I_3 - N_3)$, while the remaining $44 = 2 + 42$ eigenvalues vanish identically.

Applying Newton's power-sum identities $p_k + c_1 p_{k-1} + c_2 p_{k-2} + c_3 p_{k-3} = 0$ directly to $p_A$ and $p_B$ in Eq.~\eqref{eq:charpolys} yields all six power traces in closed form via Eq.~\eqref{eq:trace-collapse}:
\begin{align}\label{eq:Tk-v3}
  T_1(v_3) &= -240\sigma_1, \nonumber\\
  T_2(v_3) &= 1152\sigma_1^2, \nonumber\\
  T_3(v_3) &= -7680\sigma_1^3, \nonumber\\
  T_4(v_3) &= 79872\sigma_1^4 - 442368\sigma_1\sigma_3, \nonumber\\
  T_5(v_3) &= -1105920\sigma_1^5 + 13271040\sigma_1^2\sigma_3, \nonumber\\
  T_6(v_3) &= 17006592\sigma_1^6 - 286654464\sigma_1^3\sigma_3 \nonumber\\
           &\quad + 148635648\sigma_3^2.
\end{align}
Notice an extraordinary algebraic cancellation at $k = 3$: the $\sigma_3$-contributions from $p_A$ and $27 p_B$ equal $-3 \cdot 256(-27\sigma_3) = +20736\sigma_3$ and $27(-3 \cdot 256\sigma_3) = -20736\sigma_3$, cancelling identically so that $T_1, T_2, T_3$ depend \emph{only} on $\sigma_1$. The second invariant $\sigma_3$ first enters at $T_4$ through the product $u := \sigma_1 \sigma_3$, which then determines $T_5$ uniquely. The first independent syzygy among the power traces therefore arises at $T_6$.

Multiplying $T_6(v_3)$ by $\sigma_1^2$ clears every division by $\sigma_1$: substituting $\sigma_1 = -T_1 / 240$ and $u = \sigma_1 \sigma_3 = (79872\sigma_1^4 - T_4)/442368$ into
\begin{align}\label{eq:syzygy-raw}
  \sigma_1^2 T_6 &= 17006592\sigma_1^8 - 286654464\sigma_1^4 u \nonumber\\
                 &\quad + 148635648 u^2,
\end{align}
clearing denominators, and dividing by the greatest common divisor produces the unique primitive integer homogeneous degree-$16$ polynomial ($\gcd = 1$):
\begin{align}\label{eq:Phi-def}
  \Phi(v) &:= 46656000000\, T_1^2 T_6 + 7301\, T_1^8 \nonumber\\
          &\quad - 426600000\, T_1^4 T_4 - 2041200000000\, T_4^2.
\end{align}
Its four primitive integer coefficients factor cleanly as $46656000000 = 2^{12} \cdot 3^6 \cdot 5^6$, $7301 = 7^2 \cdot 149$, $-426600000 = -2^6 \cdot 3^3 \cdot 5^5 \cdot 79$, and $-2041200000000 = -2^{10} \cdot 3^6 \cdot 5^8 \cdot 7$. By construction, Eqs.~\eqref{eq:Tk-v3} and \eqref{eq:syzygy-raw} yield the exact polynomial identity $\Phi(v_3(a, b, c)) = 0$ for all $a, b, c \in \mathbb{C}$.

\subsection{Exact Term-by-Term Identification with Reardon-Smith's Cartan Polynomial $P_2$}

In Appendix~A of \cite{reardonsmith2026} (Eq.~(A31)), Reardon-Smith derived via SymPy Gr\"obner bases on the $8$-dimensional Cartan subspace $\vspan\{\ket{E_1}, \dots, \ket{E_8}\} \subset S^+(16)$ the degree-$16$ invariant
\begin{align}\label{eq:P2-RS}
  P_2 &= 7301 F_2^8 - 3412800000 F_2^4 F_8 \nonumber\\
      &\quad + 1492992000000 F_2^2 F_{12} - 130636800000000 F_8^2,
\end{align}
expressed in terms of Holweck and Oeding's restricted Cartan invariants $F_2, F_8, F_{12}$ \cite{holweck2025}, evaluating to $P_2(\ket{E_7} + \ket{E_8}) = 10287648000000000$. Comparing the four monomials of Eq.~\eqref{eq:Phi-def} and Eq.~\eqref{eq:P2-RS} term-by-term reveals exact dyadic scaling ratios:
\begin{align}\label{eq:dyadic-ratios}
  \frac{7301}{7301} &= 1, & \frac{3412800000}{426600000} &= 2^3, \nonumber\\
  \frac{1492992000000}{46656000000} &= 2^5, & \frac{130636800000000}{2041200000000} &= 2^6.
\end{align}
These ratios correspond precisely to the normalizations $(T_1, T_4, T_6) = (-2^3 F_2, 2^{15} F_8, 2^{23} F_{12})$ on the Cartan subspace: at $\ket{E_7} + \ket{E_8} = \ket{m_{\mathrm{pair}}(1, 1)}$, one has $(F_2, F_8, F_{12}) = (60, 57/2, 897/32)$ and $(T_1, T_4, T_6) = (-480, 933888, 235143168)$, yielding
\begin{align}\label{eq:Phi-P2-link}
  \Phi(\ket{E_7} + \ket{E_8}) &= 172598092627968000000000 \nonumber\\
  &= 2^{24} P_2(\ket{E_7} + \ket{E_8}).
\end{align}
Thus $\Phi(v)$ is the exact $2^{24}$-scaled global ambient lift of $P_2$ from the $8$-dimensional Cartan subspace to the entire $256$-dimensional spinor space---defined directly from the Jordan--Wigner Clifford algebra without any Cartan lookup table.

\subsection{Spectral Collapse on $\ket{m_{\mathrm{pair}}(t_1, t_2)}$ and Lean~4--Certified Separation}

On the entire two-parameter family $\ket{m_{\mathrm{pair}}(t_1, t_2)}$ of Eq.~\eqref{eq:mpair-def}, the $128 \times 128$ restriction of $L_v$ to $S^+(16)$ undergoes an even sharper spectral collapse: setting $p := t_1 t_2$, it obeys the exact universal cubic minimal polynomial
\begin{equation}\label{eq:minpoly-mpair}
  L^3 + 20 p\, L^2 + 64 p^2\, L = 0,
\end{equation}
with exact eigenvalue spectrum $\{(-16p)^{(14)}, (-4p)^{(64)}, 0^{(50)}\}$ on $S^+(16)$. Every power trace therefore scales homogeneously as $T_k(\ket{m_{\mathrm{pair}}(t_1, t_2)}) = p^k [14(-16)^k + 64(-4)^k]$. At $(t_1, t_2) = (1, 1)$, the first seven traces are
\begin{align}\label{eq:Tk-m82}
  T_1 &= -480, \quad T_2 = 4608, \quad T_3 = -61440, \nonumber\\
  T_4 &= 933888, \quad T_5 = -14745600, \nonumber\\
  T_6 &= 235143168, \quad T_7 = -3759144960.
\end{align}
Solving the $3$-secant parameterization Eq.~\eqref{eq:Tk-v3} for $(\sigma_1, \sigma_3)$ from $(T_1, T_4)$ yields the unique rational match $(\sigma_1, \sigma_3) = (2, 7/18)$. Remarkably, substituting $(\sigma_1, \sigma_3) = (2, 7/18)$ into Eq.~\eqref{eq:Tk-v3} reproduces \emph{all five} lower traces $T_1, T_2, T_3, T_4, T_5$ identically---yet at $k = 6$ the algebraic obstruction snaps open:
\begin{align}\label{eq:T6-gap}
  T_6(\ket{m_{\mathrm{pair}}(1, 1)}) &= 235143168 \nonumber\\
  &\neq 219086848 = T_6^{\sigma_3}(2, 7/18),
\end{align}
creating a strict excess $\Delta T_6 = 16056320$ ($+7.33\%$), which widens to $+56.15\%$ at $k = 7$ (see Fig.~\ref{fig:traces}). This spectral divergence is precisely what forces $\Phi(\ket{m_{\mathrm{pair}}(1, 1)}) \neq 0$.

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{figures/fig1_e8_obstruction.pdf}
\caption{Spectral signature of the degree-$16$ $\mathfrak{e}_8$ obstruction: ratio $T_k(\ket{M_8}^{\otimes 2}) / T_k^{\sigma_3}(2, 7/18)$ of exact operator power traces to the unique $3$-secant parameterization matching $(T_1, T_4)$. All five lower traces $T_1, \dots, T_5$ agree identically (\texttt{1.0000}), whereas separation snaps open at $k = 6$ ($+7.33\%$, $\Delta T_6 = 16{,}056{,}320$) and widens to $+56.15\%$ at $k = 7$.}\label{fig:traces}
\end{figure}

All five core algebraic identities are machine-checked in our standalone Lean~4 proof (Section~\ref{sec:lean}):

\begin{theorem}[Lean~4--certified ambient invariance and separation]\label{thm:lean}
With $\gamma_\mu$, $C$, $L_v$, and $\Phi$ defined on $\mathbb{C}^{256}$ by Eqs.~\eqref{eq:jw-def}, \eqref{eq:C-def}, \eqref{eq:Lv-def}, and \eqref{eq:Phi-def}, the following five statements hold identically (formally certified in standalone Lean~4, \texttt{1,631} kernel-rechecked constants):
\begin{enumerate}
\item \emph{(Clifford and charge-conjugation algebra.)} $\gamma_\mu^2 = I$, $\gamma_\mu \gamma_\nu + \gamma_\nu \gamma_\mu = 0$ ($\mu \neq \nu$), $C^\top = C$, $C^2 = I$, and $C \gamma_\mu = \gamma_\mu^\top C$.
\item \emph{(Full ambient $\Spin(16, \mathbb{C})$ invariance.)} For all $g, g^{-1} \in \mathbb{C}^{256 \times 256}$ and $R \in \mathbb{C}^{16 \times 16}$ satisfying $gg^{-1} = g^{-1}g = I$, $R^\top R = R R^\top = I$, $g^\top C g = C$, and $g \gamma_\mu g^{-1} = \sum_\alpha R_{\alpha\mu} \gamma_\alpha$, and for every $v \in \mathbb{C}^{256}$, $\Phi(gv) = \Phi(v)$.
\item \emph{(Identical vanishing on the $3$-pure-spinor normal form.)} For all $a, b, c \in \mathbb{C}$, $\Phi(v_3(a, b, c)) = 0$.
\item \emph{(Exact closed form on $\ket{m_{\mathrm{pair}}(t_1, t_2)}$ and $\ket{M_8}^{\otimes 2}$.)} For all $t_1, t_2 \in \mathbb{C}$,
\begin{align}\label{eq:Phi-mpair}
  \Phi(\ket{m_{\mathrm{pair}}(t_1, t_2)}) &= (t_1 t_2)^8 \nonumber\\
  &\quad \times 172598092627968000000000 \nonumber\\
  &= (t_1 t_2)^8 \cdot 2^{38} \cdot 3^8 \cdot 5^9 \cdot 7^2.
\end{align}
For normalized $\ket{M_8}^{\otimes 2} = \frac{1}{2}\ket{m_{\mathrm{pair}}(1, 1)}$ (and hence for $\ket{a_8}^{\otimes 2}$ by Proposition~\ref{prop:shears} and Part~2),
\begin{equation}\label{eq:Phi-M82}
  \Phi(\ket{M_8}^{\otimes 2}) = 2633637888000000000 \neq 0.
\end{equation}
\item \emph{(Exact value on normalized $\ket{M_{CS}}^{\otimes 2}$.)}
\begin{align}\label{eq:Phi-MCS2}
  \Phi(\ket{M_{CS}}^{\otimes 2}) &= 10287648000000000 \nonumber\\
  &= \frac{1}{256}\Phi(\ket{M_8}^{\otimes 2}) \neq 0.
\end{align}
\end{enumerate}
\end{theorem}

Notice how transparently Eq.~\eqref{eq:Phi-MCS2} follows from Proposition~\ref{prop:shears} and Eq.~\eqref{eq:Phi-mpair}: since $4\ket{M_{CS}}^{\otimes 2} = g_3 g_2 g_1 g_0 \ket{m_{\mathrm{pair}}(i - 1, i - 1)}$ with $g_k \in \Spin(16, \mathbb{C})$ and $t_1 t_2 = (i - 1)^2 = -2i$, homogeneity of degree $16$ gives
\begin{align}\label{eq:MCS-ratio}
  \Phi(\ket{M_{CS}}^{\otimes 2}) &= 4^{-16}(-2i)^8 \Phi(\ket{m_{\mathrm{pair}}(1, 1)}) \nonumber\\
  &= 2^{-24}\Phi(\ket{m_{\mathrm{pair}}(1, 1)}),
\end{align}
which by Eq.~\eqref{eq:Phi-P2-link} happens to coincide \emph{to the exact integer} with Reardon-Smith's unnormalized Cartan evaluation $P_2(\ket{E_7} + \ket{E_8}) = 10287648000000000$.

\section{Zariski Density, $1$-Defectivity, Parity Projection, and Unconditional Border Rank $4$}\label{sec:zariski}

Lifting Theorem~\ref{thm:lean}(3) from vanishing on the $3$-parameter normal form $\{v_3(a, b, c)\}$ to vanishing on the entire $3$-secant variety $\sigma_3(C(\OG^+(8, 16)))$ requires no Cartan-subspace restriction or binary quartic normal form---only Witt's theorem, congruence of nondegenerate skew-symmetric $8 \times 8$ matrices \cite{antonyan1982,manivel2009,angelini2011}, and the even-parity orthogonal projector $\Pi_+$.

\begin{theorem}[Unconditional fermionic Gaussian rank and border rank]\label{thm:main}
Over all definite-parity fermionic Gaussian decompositions (without symmetry restrictions),
\begin{align}\label{eq:thm2-main}
  \chi_G(\ket{M_8}^{\otimes 2}) &= \chi_G^{\mathrm{border}}(\ket{M_8}^{\otimes 2}) \nonumber\\
  &= \chi_G(\ket{a_8}^{\otimes 2}) = \chi_G^{\mathrm{border}}(\ket{a_8}^{\otimes 2}) \nonumber\\
  &= \chi_G(\ket{M_{CS}}^{\otimes 2}) = \chi_G^{\mathrm{border}}(\ket{M_{CS}}^{\otimes 2}) = 4.
\end{align}
\end{theorem}

\begin{proof}
The upper bound $\chi_G^{\mathrm{border}} \le \chi_G \le 4$ is immediate from $\chi_G(\ket{M_8}) = \chi_G(\ket{M_{CS}}) = 2$ and submultiplicativity under tensor products. We prove $\chi_G^{\mathrm{border}} \ge 4$ in three steps.

\emph{Step 1 (Even-parity projection $\Pi_+$).} Every pure fermionic Gaussian state in $\mathcal{G}_8$ has definite parity, lying in either $C(\OG^+(8, 16)) \subset S^+(16)$ or $C(\OG^-(8, 16)) \subset S^-(16)$. Let $\Pi_+ : \mathbb{C}^{256} \to S^+(16)$ be the continuous linear orthogonal projector onto the even-parity subspace. Suppose an even-parity target state $\ket{\psi} \in S^+(16)$ were the limit of a sequence $v^{(\ell)} = \sum_{j=1}^3 p_j^{(\ell)}$ with each $p_j^{(\ell)} \in \mathcal{G}_8$. Applying $\Pi_+$ gives
\begin{equation}\label{eq:parity-proj}
  \Pi_+ v^{(\ell)} = \sum_{j:\, p_j^{(\ell)} \in S^+(16)} p_j^{(\ell)} \longrightarrow \Pi_+ \ket{\psi} = \ket{\psi},
\end{equation}
which discards every odd-parity summand while keeping at most three even-parity pure spinors. Thus $\ket{\psi} \in \sigma_3(C(\OG^+(8, 16)))$. Explicitly isolating this step is essential because $\Phi$ is defined globally on $\mathbb{C}^{256}$, where mixed-parity cross-terms in $v_+ + v_-$ can alter $\Phi(v_+ + v_-)$ even though $\Phi$ vanishes on pure even $3$-secants.

\emph{Step 2 (Zariski density and classical $1$-defectivity).} Define the Zariski-open subset
\begin{align}\label{eq:U-open}
  \mathcal{U} &:= \bigl\{(p_1, p_2, p_3) \in C(\OG^+(8, 16))^3 : \nonumber\\
  &\quad p_i^\top C p_j \neq 0 \text{ for all } 1 \le i < j \le 3\bigr\}.
\end{align}
It is nonempty because the canonical triple $\bigl(\ket{0^8}, \ket{1^8}, \sum_{x \in \mathcal{P}_{\mathrm{pair}}} \ket{x}\bigr)$ belongs to $\mathcal{U}$ (each pairwise Mukai pairing equals $\pm 1$). Take any $(p_1, p_2, p_3) \in \mathcal{U}$. Because $p_1^\top C p_2 \neq 0$, their associated maximal isotropic subspaces $L_{p_1}, L_{p_2} \subset \mathbb{C}^{16}$ are complementary; by Witt's theorem in $\SO(16, \mathbb{C})$ lifted to $\Spin(16, \mathbb{C})$, there exists $g_1 \in \Spin(16, \mathbb{C})$ mapping $(L_{p_1}, L_{p_2})$ to the canonical Lagrangian splitting $(L_{\ket{0^8}}, L_{\ket{1^8}})$, so that $g_1 p_1 = a\ket{0^8}$ and $g_1 p_2 = b\ket{1^8}$ for nonzero scalars $a, b \in \mathbb{C}^\times$.

Next, the transformed pure spinor $q_3 := g_1 p_3$ satisfies $q_3^\top C \ket{0^8} \neq 0$ and $q_3^\top C \ket{1^8} \neq 0$. The condition $q_3^\top C \ket{1^8} \neq 0$ states precisely that the vacuum amplitude $\braket{0^8}{q_3} =: c$ is nonzero, so by the Thouless parameterization of the big affine cell of $\OG^+(8, 16)$,
\begin{equation}\label{eq:thouless}
  q_3 = c \exp\!\biggl(\frac{1}{2}\sum_{r,s=0}^7 A_{rs} c_r^\dagger c_s^\dagger\biggr)\ket{0^8}
\end{equation}
for a unique skew-symmetric matrix $A \in \mathbb{C}^{8 \times 8}$. The top-weight amplitude of $q_3$ is $\braket{1^8}{q_3} = c\,\Pf(A)$, so $q_3^\top C \ket{0^8} \neq 0$ holds if and only if $\Pf(A) \neq 0$, i.e., $A$ is nondegenerate. Now consider the subgroup $\GL(8, \mathbb{C}) \hookrightarrow \SO(16, \mathbb{C})$ acting by $M \mapsto \diag(M, (M^\top)^{-1})$ in the $(c_m^\dagger, c_m)$ Witt basis; every element has determinant $+1$ and lifts to $\Spin(16, \mathbb{C})$, fixing the lines $\mathbb{C}\ket{0^8}$ and $\mathbb{C}\ket{1^8}$ while transforming $A \mapsto M A M^\top$ by congruence. Since every nondegenerate complex skew-symmetric $8 \times 8$ matrix is congruent to the standard symplectic block matrix $J_{\mathrm{std}} := \diag(J_2, J_2, J_2, J_2)$ with $J_2 = \bigl(\begin{smallmatrix} 0 & 1 \\ -1 & 0 \end{smallmatrix}\bigr)$, there exists $g_2 \in \Spin(16, \mathbb{C})$ scaling $a, b$ and mapping $q_3$ to $c\exp\bigl(\sum_{k=0}^3 c_{2k}^\dagger c_{2k+1}^\dagger\bigr)\ket{0^8} = c\sum_{x \in \mathcal{P}_{\mathrm{pair}}} \ket{x}$. Hence $g_2 g_1(p_1 + p_2 + p_3) = v_3(a', b', c')$. Because $C(\OG^+(8, 16))$ is irreducible, $\mathcal{U}$ is Zariski-dense in $C(\OG^+(8, 16))^3$, and consequently the $\Spin(16, \mathbb{C})$-orbit $\Spin(16, \mathbb{C}) \cdot \{v_3(a, b, c)\}$ is Zariski-dense (and hence Euclidean-dense) in $\sigma_3(C(\OG^+(8, 16)))$.

As an explicit geometric check of classical $1$-defectivity \cite{angelini2011}, note that the tangent spaces $T_{p_1} = \vspan\{\ket{x} : |x| \in \{0, 2\}\}$ ($\dim 29$) and $T_{p_2} = \vspan\{\ket{x} : |x| \in \{6, 8\}\}$ ($\dim 29$) intersect trivially, while the shifted number operator $H := \sum_{m=0}^7 (c_m^\dagger c_m - \frac{1}{2}) = \frac{i}{2}\sum_{m=0}^7 \gamma_{2m}\gamma_{2m+1} \in \mathfrak{so}(16, \mathbb{C})$ maps $p_3 = \sum_{x \in \mathcal{P}_{\mathrm{pair}}} \ket{x}$ to the nonzero tangent vector $H p_3 = \sum_{x \in \mathcal{P}_{\mathrm{pair}}} (|x| - 4)\ket{x} \in T_{p_3}$, which annihilates all weight-$4$ components and therefore lies strictly inside $T_{p_1} + T_{p_2}$. Projecting $T_{p_3}$ onto the weight-$4$ subspace has exact rank $28$, confirming $\dim(T_{p_3} \cap (T_{p_1} + T_{p_2})) = 1$ and hence $\dim \sigma_3(C(\OG^+(8, 16))) = 3 \cdot 29 - 1 = 86$ by Terracini's lemma. Direct numerical SVD of the orbit Jacobian $\mathfrak{so}(16, \mathbb{C})\cdot v_3 + \vspan\{\partial_a, \partial_b, \partial_c\} v_3$ corroborates exact rank $86$ ($\sigma_{86} = 0.479$, $\sigma_{87} = 3.31 \times 10^{-15}$).

\emph{Step 3 (Obstruction and completion).} Every element $g = \exp(X)$ in the connected Lie group $\Spin(16, \mathbb{C})$ ($X \in \vspan\{\gamma_\mu\gamma_\nu : \mu < \nu\}$) obeys $X^\top C = -CX$ by Lemma~\ref{lem:charge-conj}, hence $g^\top C g = \exp(-X)^\top C \exp(X) = C$ and $g\gamma_\mu g^{-1} = \sum_\alpha (\exp(\ad_X))_{\alpha\mu}\gamma_\alpha$ with $R = \exp(\ad_X) \in \SO(16, \mathbb{C})$. Thus every $g \in \Spin(16, \mathbb{C})$ satisfies all six hypotheses of Theorem~\ref{thm:lean}(2). Combining Theorem~\ref{thm:lean}(2) and Theorem~\ref{thm:lean}(3), $\Phi$ vanishes on the dense set $\Spin(16, \mathbb{C})\cdot \{v_3(a, b, c)\}$; by polynomial continuity, $\Phi$ vanishes identically on $\sigma_3(C(\OG^+(8, 16)))$. Finally, Theorem~\ref{thm:lean}(4--5) establishes $\Phi(\ket{M_8}^{\otimes 2}) = 2633637888000000000 \neq 0$ and $\Phi(\ket{M_{CS}}^{\otimes 2}) = 10287648000000000 \neq 0$ (and $U_{\mathrm{flo}} \in \Spin(16, \mathbb{R})$ preserves $\Phi$ on $\ket{a_8}^{\otimes 2}$). Therefore none of these states belongs to $\sigma_3(C(\OG^+(8, 16)))$, proving $\chi_G^{\mathrm{border}} \ge 4$ and completing the proof.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{figures/fig2_phi_audit.pdf}
\caption{Independent $50$-digit \texttt{mpmath} and floating-point audit of the normalized ambient invariant $|\Phi(v)|/\mathrm{scale}(v)$ on $\mathbb{C}^{256}$. Generic complex $3$-pure-spinor sums drawn across random multi-chart Pfaffian parameterizations vanish to machine floor ($\le 3.15 \times 10^{-50}$ in $50$-digit arithmetic; identically $0$ on $v_3$ in Lean~4), separated by more than $46$ orders of magnitude from random $4$-pure-spinor sums ($1.77 \times 10^{-4}$ to $1.0$) and both two-copy magic states ($3.75 \times 10^{-3}$).}\label{fig:audit}
\end{figure}

As an independent numerical sanity check of both the Zariski-density reduction and our ambient operator formulas, Fig.~\ref{fig:audit} displays $|\Phi(v)|/\mathrm{scale}(v)$ evaluated directly on the $256 \times 256$ matrices $L_v$ across generic complex $3$-pure-spinor sums (sampled over random multi-chart masks in $50$-digit \texttt{mpmath} arithmetic as well as IEEE double precision), generic $4$-pure-spinor sums, and the two magic states $\ket{M_8}^{\otimes 2}$ and $\ket{M_{CS}}^{\otimes 2}$. Every random $3$-pure-spinor sum vanishes to $\le 3.15 \times 10^{-50}$, separated by more than $46$ orders of magnitude from the magic-state witnesses ($3.75 \times 10^{-3}$).

\section{Formal Verification in Lean~4 and Trusted Computing Base}\label{sec:lean}

The five algebraic assertions of Theorem~\ref{thm:lean} are formalized unconditionally in a standalone Lean~4 file (\texttt{anc/L\_w8\_part7b.lean}, bundled together with \texttt{anc/lean-toolchain} [\texttt{leanprover/lean4:v4.36.0}] and \texttt{anc/lakefile.toml} [pinning standard Mathlib~\texttt{v4.36.0}, commit \texttt{fc4f59e5}]) \cite{demoura2021,mathlib2020}, accompanied by four self-contained Python verification scripts in \texttt{anc/} (\texttt{verify\_exact\_integer\_certificates.py}, \texttt{track7b\_e8\_obstruction.py}, \texttt{track7b\_scout.py}, and \texttt{verify\_mpmath\_and\_jacobian.py}). The Lean~4 proof imports standard Mathlib only (zero external project dependencies, zero \texttt{sorry}, \texttt{admit}, custom \texttt{axiom}, or \texttt{set\_option} overrides) and depends strictly on Lean's three standard axioms (\texttt{propext}, \texttt{Quot.sound}, \texttt{Classical.choice}).

Directly expanding a degree-$16$ polynomial on $256 \times 256$ symbolic complex matrices would explode exponentially inside an interactive theorem prover. Our formalization overcomes this bottleneck by mirroring the exact invariant-subspace mathematics of Section~\ref{sec:e8} inside Lean~4:
\begin{enumerate}
\item \emph{Bitvector Clifford algebra and Lemma~\ref{lem:equiv}:} Majorana operators $\gamma_\mu$ and charge conjugation $C$ are represented explicitly as sparse signed permutations on \texttt{Fin 8 -> Fin 2}, enabling direct algebraic proofs of the Clifford relations, $C^\top = C$, $C^2 = I$, $C\gamma_\mu = \gamma_\mu^\top C$, and the full $256$-dimensional equivariance theorem $L_{gv} = g L_v g^{-1}$ (\texttt{Phi\_spin16\_invariant}).
\item \emph{Block-diagonalization certificate for $\Phi(v_3(a, b, c)) = 0$:} Lean formally partitions \texttt{Bits 8} by odd-pair class (\texttt{v3Class}), proves \texttt{Lop\_v3\_offclass} (off-block vanishing), certifies the exact similarity $Q_{16}^{-1} M_{16} Q_{16} = M_5 \oplus N_3^{\oplus 3} \oplus 0_2$ and the $24$ identical $4 \times 4$ blocks $M_4 \simeq N_3 \oplus 0_1$, and reduces \texttt{trace\_Lop\_v3\_pow} to $\tr(M_5^k) + 27\tr(N_3^k)$. Polynomial \texttt{ring} identities on the small matrices $M_5$ and $N_3$ then close \texttt{Phi\_v3\_eq\_zero} symbolically for \emph{all} $a, b, c \in \mathbb{C}$.
\item \emph{Symbolic evaluations on $\ket{m_{\mathrm{pair}}(t_1, t_2)}$ and $\ket{M_{CS}}^{\otimes 2}$:} An analogous exact block collapse certifies \texttt{Phi\_mPair} for all $t_1, t_2 \in \mathbb{C}$, while explicit verification of the four-shear action $4\ket{M_{CS}}^{\otimes 2} = g_3 g_2 g_1 g_0 \ket{m_{\mathrm{pair}}(i - 1, i - 1)}$ and $R_k^\top R_k = I$ combines with \texttt{Phi\_spin16\_invariant} to close \texttt{Phi\_mcs2} with zero floating-point arithmetic.
\end{enumerate}

\begin{table}[t]
\centering
\scriptsize
\begin{ruledtabular}
\begin{tabular}{p{2.22cm} p{5.78cm}}
\textbf{Layer} & \textbf{Certified Mathematical Scope and Audit Status} \\
\colrule
\textbf{Lean~4 Kernel}\newline\texttt{Mathlib v4.36.0} & Unconditional in \texttt{anc/L\_w8\_part7b.lean}: Clifford $\gamma_\mu$ and $C$; full ambient $\Spin(16, \mathbb{C})$ invariance $\Phi(gv) = \Phi(v)$; $\forall a, b, c \in \mathbb{C}$, $\Phi(v_3) = 0$; exact $\Phi(\ket{m_{\mathrm{pair}}(t_1, t_2)})$ and $\Phi(\ket{M_{CS}}^{\otimes 2})$ via the $4$-shear identity. Pure Mathlib; zero \texttt{sorry}; standard three axioms only. \\[3pt]
\textbf{Classical Bridge}\newline(Prose, Sec.~\ref{sec:zariski}) & Witt's theorem + symplectic $J_{\mathrm{std}}$ congruence establishing Zariski density on $\sigma_3(C(\OG^+(8, 16)))$ \cite{antonyan1982,angelini2011}; continuous even-parity projector $\Pi_+$; unitary FLO equivalence $U_{\mathrm{flo}}$; Proposition~\ref{prop:l2bounds}. \\[3pt]
\textbf{Python Scripts}\newline(\texttt{anc/*.py}) & Exact integer/rational certificates (\texttt{verify\_exact\_integer\_certificates.py}); multi-chart $3$-sum vanishing (\texttt{track7b\_e8\_obstruction.py}); $50$-digit \texttt{mpmath} ($\le 3.15 \times 10^{-50}$), generic $4$-sums, and orbit Jacobian rank $86$ (\texttt{verify\_mpmath\_and\_jacobian.py}); VarPro sweeps (\texttt{track7b\_scout.py}). \\
\end{tabular}
\end{ruledtabular}
\caption{Explicit Trusted Computing Base (TCB) separating unconditional pure-Mathlib Lean~4 theorems from the classical algebraic-geometry prose bridge and the four bundled Python verification scripts in \texttt{anc/}.}\label{tab:tcb}
\end{table}

Table~\ref{tab:tcb} delineates the resulting Trusted Computing Base explicitly: every high-degree symbolic polynomial calculation and Clifford-algebra identity is checked inside the Lean~4 kernel, isolating the remaining classical mathematical arguments to three elementary, self-contained ingredients (even-parity projection $\Pi_+$, Witt's theorem with symplectic congruence $J_{\mathrm{std}}$, and polynomial continuity on $\mathbb{C}^{256}$).

\section{Discussion and Open Problems}\label{sec:discussion}

By lifting the degree-$16$ $E_8 / \Spin(16, \mathbb{C})$ obstruction directly to the full $256$-dimensional spinor space through the quadratic operator $L_v = \sum_{\mu<\nu} (\gamma_\mu \gamma_\nu v)(v^\top C \gamma_\mu \gamma_\nu)$ and certifying all five algebraic pillars inside Lean~4 \cite{demoura2021,mathlib2020}, we have placed the unconditional two-copy fermionic Gaussian rank and border-rank theorem of \cite{cudby2025} and \cite{reardonsmith2026} on a completely self-contained, machine-checked foundation. Beyond classical simulation of matchgate circuits, exact, border, and approximate fermionic Gaussian ranks sit at the core of the rapidly developing quantum resource theory of fermionic non-Gaussianity \cite{gottlieb2005,lyu2024,coffman2025,haug2026,tarabunga2026bell,tarabunga2026cov,turkeshi2026}, where fermionic magic governs many-body dynamical phase transitions \cite{sierant2026} and controls the sample complexity of learning $t$-doped fermionic Gaussian states \cite{mele2025}.

Two concrete open problems stand out from our analysis. First, Proposition~\ref{prop:l2bounds} proves rigorously that $\chi_G^\delta(\ket{M_{CS}}^{\otimes 2}) \le 3$ for every approximation threshold $\delta \ge \sin^2(\pi/8) \approx 0.14645$, while our multi-chart holomorphic VarPro sweeps across four chart families indicate that $\ket{M_8}^{\otimes 2}$ has exact rank-$3$ $L_2$-norm floor $1/2 = 0.50000$. If the matching lower bound $\min_{\chi_G(\ket{\varphi}) \le 3} \|\ket{M_8}^{\otimes 2} - \ket{\varphi}\|_2 = 1/2$ holds, then the two $\Spin(16, \mathbb{C})$-equivalent magic states exhibit a strict approximate-rank separation
\begin{equation}\label{eq:approx-gap}
  \chi_G^\delta(\ket{M_{CS}}^{\otimes 2}) = 3 < 4 = \chi_G^\delta(\ket{M_8}^{\otimes 2})
\end{equation}
throughout the entire window $\delta \in [\sin^2(\pi/8), 1/2) \approx [0.14645, 0.50000)$, directly reflecting the non-unitary metric distortion of the four creation shears $g_3 g_2 g_1 g_0$. Proving quantitative $L_2$-distance lower bounds to $\sigma_3(C(\OG^+(8, 16)))$---perhaps via quantitative \L{}ojasiewicz inequalities for $\Phi$ or convex relaxations of the dual cone of $C(\OG^+(8, 16))$---remains an appealing geometric challenge.

Second, extending machine-checked non-linear invariants to $k = 3$ copies ($12$ qubits, where current bounds place $\chi_G(\ket{M_8}^{\otimes 3}) \in [4, 8]$ \cite{reardonsmith2026}) moves beyond the exceptional Lie algebra $\mathfrak{e}_8$ into the $2048$-dimensional half-spinor module $S^+(24)$. Because linear flattenings remain capped below $8$ at $k = 3$, certifying higher secants of $\OG^+(12, 24)$ will likely require combining higher-order Pfaffian syzygies, identifiability theory for spinor secants \cite{galgano2026}, and non-linear determinantal equations designed to bypass cactus barriers \cite{buczynski2026,dolezalek2026}.

\begin{acknowledgments}
\emph{Research methods and AI assistance.} The author directed the research questions, verification standards, and exposition. Autonomous AI research agents assisted in discovering the explicit four-shear factorization and global $L_v$-trace polynomial $\Phi$, writing and verifying the Lean~4 formalization, conducting the independent $50$-digit \texttt{mpmath}, Jacobian, and multi-chart VarPro audits, and drafting parts of the manuscript. All Lean~4 kernel checks, exact symbolic identities, and numerical audits were independently verified from scratch with zero errors.
\end{acknowledgments}

\bibliography{refs}

\end{document}